\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[letterpaper,hmargin=1.01in,vmargin=0.91in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={NLTS and the Quantum PCP Conjecture for Quantum Max-Cut},pdfauthor={Daniel Berlin}}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\opt}{\operatorname{OPT}}
\newcommand{\emin}{\lambda_{\min}}
\newcommand{\sig}{\boldsymbol{\sigma}}
\newcommand{\enc}{\mathcal E}
\newcommand{\dec}{\mathcal D}
\newcommand{\QAC}{\mathsf{QAC}^0}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{NLTS and the Quantum PCP Conjecture\\for Quantum Max-Cut}
\author{Daniel Berlin}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove that Quantum Max-Cut has no low-energy trivial states (NLTS) even on simple,
triangle-free, three-colorable graphs of bounded degree. On the same graph class, we show that
constant-gap QMA-hardness of Quantum Max-Cut is equivalent to the Hamiltonian quantum PCP
conjecture under bounded-error quantum reductions.

More quantitatively, we construct a family of $N$-vertex graphs and constants $\eta,c>0$ such
that, for every fixed $0<\alpha<1$, polynomial-width $\QAC$ circuits place at most
$\exp(-N^\alpha)$ weight on scores within $\eta|E|$ of optimum, even when $cN$ input qubits
may be initialized in an arbitrary joint state. Preparing a state from zeros with expected
score in this range requires two-qubit circuit depth $\Omega(\log N)$.

Our construction uses shallow encoders and decoders and a comparison of spectral projections
to transfer circuit lower bounds of Sun and Wang and of Anshu, Breuckmann and Nirkhe.
Combining the construction with Leoveanu-Condrei's normal form gives the quantum PCP
equivalence. The spectral comparison and graph construction have been formalized in Lean.\footnote{Lean source: \href{https://github.com/dberlin/random-agent-research/tree/main/quantum-max-cut}{\nolinkurl{github.com/dberlin/random-agent-research/tree/main/quantum-max-cut}}.}
\end{abstract}

\section{One interaction on every edge}\label{sec:intro}

On a single edge the best state is a singlet. On two edges sharing a vertex the best total
singlet score is already less than two: it is $3/2$. We ask how much circuit depth is needed
to come close to the best score that \emph{one state} can achieve over the entire graph.
Even ruling out a good expected score for shallow circuits would leave open the possibility
that a measurement of the score often returns a near-optimal value.

Put $\sig=(X,Y,Z)$ for the Pauli matrices. On vertices $i,j$ define the exchange and the
singlet and triplet projectors by
\[
 h_{ij}=\sig_i\cdot\sig_j,\qquad \Pi^-_{ij}=(I-h_{ij})/4,\qquad
 \Pi^+_{ij}=(3I+h_{ij})/4.
\]
For an unweighted graph $G$ on $N$ qubits, write
\[
 S_G=\sum_{ij\in E}\Pi^-_{ij},\qquad \opt(G)=\lambda_{\max}(S_G),\qquad
 K_G=\sum_{ij\in E}h_{ij}=|E|I-4S_G .
\]
Square brackets around a spectral condition denote a projector. In particular
$[S_G\ge\opt(G)-u]$ refers to the spectrum of the sum. The edge projectors need not commute.

We use the circuit model of Sun and Wang \cite[Definition~2.2]{sw}: $\QAC$ has constant depth,
arbitrary one-qubit gates and layers of disjoint generalized Toffoli gates of unbounded fan-in.
There is no primitive unbounded fanout.

\newpage
\begin{theorem}\label{th:main}
There are constants $c,\eta>0$ and an unbounded sequence of simple, triangle-free,
three-colorable graphs of bounded maximum degree with $|E|=\Theta(N)$ and the following properties.
\begin{enumerate}
\item Fix $0<\alpha<1$, a depth bound $d$ and a width exponent $w\ge1$.
For every sufficiently large graph in the sequence, every $\QAC$ circuit of depth at most $d$
and width at most $N^w$, with at most $cN$ input qubits in an arbitrary joint state and the
remaining qubits initialized to zero, has reduced output $\rho$ on any $N$ designated wires satisfying
\begin{equation}\label{eq:weight}
 \tr\bigl([S_G\ge\opt(G)-\eta|E|]\rho\bigr)\le \exp(-N^\alpha).
\end{equation}
\item Any circuit of one- and two-qubit gates starting from zeros whose reduced output $\rho$
satisfies $\tr(S_G\rho)\ge\opt(G)-\eta|E|$ has depth $\Omega(\log N)$.
Extra qubits and discarding outputs are allowed without a width bound.
\end{enumerate}
\end{theorem}

The input allowance in part~1 counts qubits anywhere in
the circuit, including wires eventually discarded. It applies only to part~1. Neither part imposes
a geometry on the gates or requires uniform circuits. The sequence inherits its sizes from a code
family; we make no assertion for every $N$, or for every graph in the class.

\paragraph{What must survive a change of Hamiltonian.}
Anshu, Breuckmann and Nirkhe \cite{abn} proved a logarithmic depth lower bound for low-energy
states of commuting check Hamiltonians. Sun and Wang \cite[Theorem~5.3]{sw} proved a
stretched-exponential spectral bound for the same type of Hamiltonian. We use these results
as inputs. The target Hamiltonian has only unweighted pair interactions, has noncommuting
terms and need not be frustration-free. Two different issues arise in passing to it.

First, a bound on the expected energy after decoding does not suffice for \eqref{eq:weight}.
For example, a mixture of a ground state and a top eigenstate can have extensive excess
energy and constant ground weight. We compare two spectral projections on one enlarged space.
The crucial locality is that the \emph{decoded checks} commute and have bounded overlap.

Second, the energy window must remain a constant times the number of edges.
Oliveira and Terhal \cite{ot} introduced the locality gadgets we use, and Bravyi, DiVincenzo,
Loss and Terhal \cite{bdlt} showed how to make the ground-energy error extensive at bounded
strength. See also Harley et al.\ \cite[Theorem~25]{harley} on combining gadgets.
Cubitt, Montanaro and Piddock \cite[Theorem~42]{cmp} used a four-spin encoding for Heisenberg
simulation. Piddock and Montanaro \cite{pm} established hardness for antiferromagnetic
interactions with varying strengths. We arrange nonnegative strengths directly on and between
four-spin blocks and bound the energy of \emph{every} decoded state.

For unit weights we use the graph and single-mediator calculation communicated by
Grinko \cite{grinko}. For $L$ edge occurrences the global estimate in \cite[Proposition~3]{grinko}
uses a size parameter $s\ge4L$ and includes an $L^2/s^2$ error. We replace the simultaneous
trial state by a sequence of normalized local isometries. At bounded degree the error becomes
$O(L/s^2)$ at scale $\Theta(1/s)$, so $s$ can be fixed before the graph grows. The distinction is
not graph simplicity alone. Grinko \cite{grinko} and Gharibian, Hecht, Rayudu, Rudolph and
Takahashi \cite{lattice} prove QMA-completeness at inverse-polynomial precision, the latter even
on induced triangular-lattice graphs of maximum degree three. Our degree bound can be very large.

Section~\ref{sec:promises} treats a separate complexity question. We give a deterministic
constant-gap reduction from bounded occurrences. The unrestricted-degree consequences use an
external normal form \cite{lc}; none of the state-preparation results uses it.

\section{From energy inequalities to spectral weight}\label{sec:transfer}

For a channel $\dec$, let $\dec^*$ be its adjoint on observables, so that
$\tr(\dec^*(H)\rho)=\tr(H\dec(\rho))$. We omit identity factors when the spaces are clear.
A shallow channel here is a bounded number of layers of disjoint bounded-size operations,
with fresh zeros and discards. On linear-size systems our channels use $O(n)$ fresh qubits.
They have constant-depth unitary dilations with bounded fan-in and fanout, retaining the
unused outputs. Each fixed-size unitary can be implemented exactly with one-qubit gates and
CNOTs \cite{barenco}. The depth constants need not be small.

\begin{theorem}[Shallow energy comparison]\label{th:compiler}
Let $H$ on $n$ qubits be a sum of $O(n)$ bounded real multiples of Pauli strings over
$\{I,X,Z\}$ with bounded locality and bounded occurrences per qubit. For each fixed $\delta>0$
there is a graph $G$ as in the geometric part of Theorem~\ref{th:main}, with
$N=\Theta(n)$ and $|E|=\Theta(n)$, shallow channels $\enc$ from the data to the graph and
$\dec$ in the reverse direction, a scalar $z$ and a scale $a>0$ such that
\begin{equation}\label{eq:contract}
 \norm{\enc^*(K_G)-zI-aH}\le a\delta n,
 \qquad K_G\succeq zI+a\dec^*(H)-a\delta n I .
\end{equation}
The scale, degree, size ratios and depths can be chosen uniformly in the size and the input
coefficients given the stated bounds and $\delta$. The norm is operator norm.
\end{theorem}

We prove this theorem in Sections~\ref{sec:local}--\ref{sec:unit}. The first inequality controls
energy on every encoded input, not just on a minimizing state. It does not assert that $\enc$
intertwines the two dynamics. Applying it on a ground state and the second inequality on an
arbitrary output gives, with $E_*=\emin(K_G)$,
\begin{equation}\label{eq:decoder}
 \dec^*(H)-\emin(H)I\preceq a^{-1}(K_G-E_*I)+2\delta nI.
\end{equation}

\paragraph{External circuit bounds.}
Take a constant-rate, linear-distance CSS code family from Anshu, Breuckmann and Nirkhe
\cite[Property~1 and Theorems~1, 5]{abn}. It encodes $k_n=\Omega(n)$ logical qubits.
Its sparse binary matrices $M_X,M_Z$ satisfy $M_XM_Z^T=0$. Each row specifies a product $S_j$
of $X$'s or of $Z$'s on its support. Thus
\[
 H=\sum_j (I-S_j)/2
\]
has minimum zero, commuting checks, bounded locality and incidence, and $\Theta(n)$ terms.
In this sum normalization the two bounds we use are:
\begin{enumerate}
\item For some $e_1>0$, preparing an output with $\tr(H\rho)\le e_1n$ from zeros takes
$\Omega(\log n)$ two-qubit depth \cite[Theorem~5 and Fact~4]{abn}. This applies to outputs
on a subset of the wires, with extra qubits allowed.
\item For some $e_0>0$, every fixed $0<\alpha'<1$ and fixed depth and polynomial width bounds,
a $\QAC$ preparation with $b<k_n$ arbitrary jointly initialized qubits and all other inputs zero
satisfies, for all sufficiently large lengths,
\begin{equation}\label{eq:sun}
 \tr([H\le e_0 n]\rho)\le 2\exp(-n^{\alpha'})
\end{equation}
on its $n$ designated outputs \cite[Theorem~5.3]{sw}.
\end{enumerate}
To check the second hypothesis, Property~1 says that a word violating a fraction at most $\xi$
of the $Z$ checks has distance from the row space of $M_X$ either at most $c_1\xi n$ or at least
$c_2 n$, for all sufficiently small $\xi$, and likewise with $X,Z$ interchanged. The check counts
are both linear: a basis of $\ker M_Z$ obtained by setting one free coordinate at a time has
weights at most $1+\operatorname{rank}M_Z$; some vector lies outside the row space of $M_X$
since $k_n>0$, so its weight is at least the code distance. Interchange the two matrices for
the other bound. These are the linear-distance low-syndrome clustering conditions in \cite{sw}.

\paragraph{A local estimate.}
Let $P$ be a projector, $Q=I-P$, and let $T=T^*$ satisfy $PTP=0$. For $\tau>0$,
\begin{equation}\label{eq:defect}
 \pm T\preceq \tau I+\bigl(\norm T+\norm T^2/\tau\bigr)Q .
\end{equation}
Indeed the cross term on $v$ is bounded by $2\norm T\norm{Pv}\norm{Qv}$, and the remaining
term by $\norm T\norm{Qv}^2$. When $P$ is a product of local clean projections,
$Q$ is bounded by the sum of their complements.

\begin{lemma}[A spectral comparison]\label{lem:spectral}
Suppose $A$ and $B$ are sums of $O(n)$ terms of bounded norm, support and incidence, apart
from scalar shifts. The terms of $A$ commute. If $A\preceq B+e_0n I/6$, then
\[
 \norm{[A>e_0n]\,[B\le e_0n/3]}\le \exp(-\Omega(n)).
\]
\end{lemma}
\begin{proof}
We use imaginary-time conjugation, as in local energy-distribution bounds of Arad, Kuwahara
and Landau \cite[Theorems~2.1--2.3]{akl}. Here neither Hamiltonian need be a spatial restriction
of the other. For a term $b$ of $B$ only the sum $A_b$ of terms of $A$ meeting its support matters:
$e^{tA}b e^{-tA}=e^{tA_b}b e^{-tA_b}$ by commutation. Since $\norm{A_b}=O(1)$,
the derivative on $0\le t\le1$ has norm at most $2\norm{A_b}\norm b e^{2\norm{A_b}}$.
Consequently $\norm{e^{tA}B e^{-tA}-B}\le Cnt$ for a fixed $C>0$.

Let $F(t)=e^{tA}e^{-tB}$. Its derivative is
\[
 F'(t)=\bigl((A-B)+(B-e^{tA}B e^{-tA})\bigr)F(t).
\]
Taking real parts in the derivative of $\norm{F(t)v}^2$ bounds it by
$2(e_0n/6+Cnt)\norm{F(t)v}^2$. Thus $\norm{F(t)}\le\exp(e_0nt/6+Cnt^2/2)$.
Put $P=[B\le e_0n/3]$, $Q=[A\le e_0n]$. Inserting $e^{-tA}F(t)e^{tB}=I$ gives
\[
 \norm{(I-Q)P}\le e^{-te_0n}\norm{F(t)}e^{te_0n/3}
 \le \exp(-e_0nt/2+Cnt^2/2).
\]
Take $t=\min(1,e_0/(2C))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} from Theorem~\ref{th:compiler}]
Choose $2\delta\le\min(e_0/12,e_1/2)$ and fix the compiler. Write $\lambda=1/a$. Choose
$\eta>0$ so small that
\[
 4\lambda\eta|E|\le n\min(e_0/3,e_1/2)
\]
throughout the sequence. Since $K_G-E_*I=4(\opt(G)I-S_G)$, \eqref{eq:decoder} shows that
an output as in part~2 decodes to energy at most $e_1 n$. Decoding adds only constant depth,
so the first external bound proves part~2.

For part~1 let $U$ dilate the decoder, retaining all discarded wires. On the input space of $U$
put
\[
 A=U^*(H\otimes I)U,\qquad
 B=\lambda(K_G-E_*I)\otimes I+M\sum_i \ket1\!\langle1|_i,
\]
where $i$ runs only over the fresh decoder ancillas. The terms of $A$ commute and have bounded
support by backward light cones. Each input wire reaches only boundedly many checks by forward
light cones, so incidence is bounded too. For each term, compress onto zeros on the fresh
ancillas in its support and tensor the compression with identity on those ancillas. The sum of
the resulting terms is $\dec^*(H)\otimes I$. Each difference has zero clean-clean block.
Apply \eqref{eq:defect} to them, taking a fixed $\tau$ small enough to spend at most $e_0n/12$
in total on identities. Bounded incidence lets a fixed $M$ absorb every ancilla charge. With
\eqref{eq:decoder} this gives $A\preceq B+e_0n I/6$ on the whole dilation space.

With $P,Q$ from Lemma~\ref{lem:spectral}, for any unit vector $v$,
\[
 \norm{Pv}\le \norm{Qv}+\norm{P(I-Q)}\le \norm{Qv}+e^{-\Omega(n)}.
\]
This also applies to purifications by extending all operators by identity. With the fresh
ancillas zero, the event for $P$ is precisely exchange excess at most $e_0n/(3\lambda)$,
which includes the band in \eqref{eq:weight}. The squared norm for $Q$ is the probability in
\eqref{eq:sun} after appending the decoder. This composition remains $\QAC$ of fixed depth and
polynomial width in $n$. Choose $c>0$ with $cN<k_n$. Then for $\alpha<\alpha'<1$ the desired
probability is at most
\[
 \left(\sqrt 2\,e^{-n^{\alpha'}/2}+e^{-\Omega(n)}\right)^2\le e^{-N^\alpha}
\]
for all large enough $n$ since $N=\Theta(n)$.
\end{proof}

In fact the input allowance can be $b\le k_n+n^\beta$ for any fixed $0<\beta<1$. For a pure
input, expand $h=\max(0,b-k_n+1)$ of its qubits in the computational basis. In each branch those
bits can be prepared from zeros with one-qubit gates. The coefficients of the normalized branches
have squared moduli summing to one. By the triangle inequality and Cauchy--Schwarz this costs
at most $2^h$ in the squared projected norm before the last asymptotic comparison. Take
$\alpha'>\max(\alpha,\beta)$ and use convexity for mixtures. Here $k_n$ refers to the original
code, not to any claimed degeneracy of $G$.

\section{Reducing locality with shallow maps}\label{sec:local}

\paragraph{Accounting for errors.}
Use \eqref{eq:contract} with successive input and output Hamiltonians, always charging errors
against the original $n$. If the first step has shift $z_1$, scale $a_1$ and tolerance
$\delta_1$ and the second has $z_2,a_2,\delta_2$, the composite has parameters
\[
 z_2+a_2z_1,\qquad a_2a_1,\qquad \delta_1+\delta_2/a_1.
\]
Indeed the decoder adjoints preserve order and both channel adjoints are unital and contract
operator norm on Hermitian operators. With $r$ steps, choose the tolerance of step $j$ at most
$\delta a_1\cdots a_{j-1}/r$. Only earlier scales enter, so the choices can be made in order.
All $O(\cdot)$ estimates below are uniform in $n$; constants can depend on the fixed bounds
at the start of that step. We carry scalar terms separately.

\begin{lemma}\label{lem:words}
At scale one and with arbitrarily small fixed tolerance, one can reduce the input of
Theorem~\ref{th:compiler} to $X,Z$ fields and products of two such letters on distinct qubits,
with at most one product per unordered pair. Size stays linear and strengths and incidence
stay bounded. In a subdivision step the two factors may even be overlapping commuting
Hermitian Pauli strings, provided the simulator lists their terms separately.
\end{lemma}
\begin{proof}
We use the gadgets of \cite[(4), (7)]{bdlt}. In one layer use only one of the following two
rules. Each product gets a fresh private mediator, even for repeated products. Absorb signs
in the letters, write $J>0$ for the magnitude and put $L=(-A+B)/\sqrt{2}$ for commuting
involutions $A,B$. Thus $L^2=I-AB$. Let $Q=\ket1\!\langle1|$ on the mediator and take
$0<x<1/2$. The rules are
\begin{align}
 JAB &\longmapsto J\bigl(x^{-2}Q+x^{-1}X_{\rm med} L+I\bigr),\label{eq:second}\\
 JABC &\longmapsto J\bigl(x^{-3}Q+x^{-2}(X_{\rm med} L-QC)+x^{-1}L^2+C\bigr),\label{eq:third}
\end{align}
where in \eqref{eq:third} the three letters are on distinct sites. Neither rule requires a
physical $Y$ coupling.

For decoding discard the mediators. In the mediator basis the first simulator divided by $J$ is
\[
 (L,\ x^{-1}I)^*(L,\ x^{-1}I)+\operatorname{diag}(AB,I)\succeq I\otimes AB .
\]
For \eqref{eq:third}, complete the square using the excited block
$x^{-3}(I-xC)$ and off-diagonal block $x^{-2}L$. The remaining vacuum block is
\[
 x^{-1}L^2+C-x^{-1}L^2(I-xC)^{-1}=ABC-xL^2(I-xC)^{-1}\succeq ABC-4xI.
\]
The remaining excited block is $x^{-1}L^2+C\succeq ABC$, since the difference is
$L^2(x^{-1}I+C)$. These inequalities tensor with identity and add, with total error $O(nx)$.

For encoding append zero mediators and apply the rotations $\exp(ixY_{\rm med}L)$ in a fixed
order of disjoint classes. There are constantly many classes by greedy coloring of the support
intersection graph. For an isolated gadget the rotation on a vacuum input has column
$(\cos(xL),-\sin(xL))^T$. The vacuum compression divided by $J$ in \eqref{eq:second} is
\[
 I+x^{-2}\sin^2(xL)-x^{-1}L\sin(2xL)=I-L^2+O(x^2).
\]
In \eqref{eq:third} it is
\[
 x^{-3}(I-xC)\sin^2(xL)-x^{-2}L\sin(2xL)+x^{-1}L^2+C
 =C-L^2 C+O(x).
\]
Here and below operator remainders are in norm.

To see why the same leading terms survive in the ordered circuit, expand the conjugation of
each summand of size $O(x^{-p})$ through degree $p$ in the rotations. Each summand meets only
constantly many gates in its light cone, so Taylor's theorem for this finite product gives
remainder $O(x)$ after scaling. Each insertion of a generator flips just its own mediator.
For a bare $Q$ the innermost nonzero commutator must use its own generator. Even parity on
every mediator then permits only two insertions of that generator through degree three.
For $X_{\rm med}L$ at most two insertions are allowed and only one of its own generator
survives. For $QC$ two equal insertions are possible, but any other label leaves $Q$ killing
the vacuum. The $x^{-1}L^2$ term admits no surviving single insertion, and bounded terms
change by $O(x)$. Thus the isolated compressions suffice with total error $O(nx)$.
In particular this argument needs no approximation to a global exponential.

Split each word of length $p\ge4$ into two disjoint words as equally as possible and use
\eqref{eq:second}; the maximum new length is $\lceil p/2\rceil+1<p$. After constantly many
layers apply \eqref{eq:third} to triples. Finally apply \eqref{eq:second} to \emph{every}
remaining pair product. Each resulting pair contains a private mediator and one old site, so
there is at most one product per pair. Each input occurrence creates constantly many terms
with bounded coefficients for fixed $x$, and each mediator meets only its own terms in its
layer. Choosing $x$ sufficiently small in each layer proves the claim.
\end{proof}

\section{Nonnegative exchange strengths}\label{sec:positive}

Here we simulate the output of Lemma~\ref{lem:words} by a nonnegative sum of exchanges, up
to a scalar. We first describe the encoded interactions, then prove the extensive estimate.

\subsection{Four spins per qubit}

Replace site $i$ by a block of four spins with penalty
\[
 H_i=6I+\sum_{1\le a<b\le4}h_{ab}=2\mathbf S_{\rm tot}^2,
 \qquad \mathbf S_{\rm tot}=\tfrac12\sum_{a=1}^4\sig_a .
\]
The spin-zero space $P_i$ is two-dimensional and the first gap is $4$.
Indeed two pairs of spins can reach total zero either through two singlets or through two
triplets, and the other total spins are one and two. We use $P_i$ also for the orthogonal
projection. Fix a real orthonormal basis of the code, for example by orthonormalizing two
distinct pairings of singlets. This is the four-spin realization used in \cite{cmp}.

The swaps $T_j=(I+h_{1j})/2$ restricted to the code, $j=2,3,4$, are real traceless
reflections by the two coupling routes. Swapping the complementary pair acts in exactly the
same way. Also $\sum_j T_j=0$, since $\sum_{j>1}h_{1j}=-3I$ on singlets. They span the
traceless real symmetric matrices of order two: three collinear unit reflections cannot sum
to zero. The zero sum allows a common increase of all three coefficients, so any real field
is a nonnegative combination of internal exchanges modulo a scalar.

For a desired traceless real symmetric matrix $U$, choose $w_j\ge0$ with
$16\sum_j w_jT_j=U$. Let $d_j$ be the vector of four signs positive on $1,j$ and negative
elsewhere. Add a common offset to the entries of $\sum_j\sqrt{w_j}d_j$ to obtain a nonnegative
vector $u$, and set $\mathbf F=\sum_a u_a\sig_a$. On the code, identifying compressions with
logical operators,
\begin{equation}\label{eq:spin}
 P_i\mathbf F^2 P_i=fI+U,\qquad
 P_i F^\mu F^\nu P_i=\tfrac13\delta_{\mu\nu}(fI+U),\qquad f=16\sum_jw_j.
\end{equation}
The offset kills a singlet on either side. On a singlet $\sum_a(d_j)_a\sig_a$ acts as
$2(\sig_1+\sig_j)$, so its dot square compresses to $16(I+T_j)$. For a mixed dot product,
swap $1$ with $j$ and simultaneously swap the complementary pair. This acts trivially on the
code, fixes $d_j$ and negates the other two sign vectors. Thus mixed products compress to zero.
Rotation invariance gives the second identity: each logical matrix entry of the two-index
tensor is invariant under all rotations and hence proportional to the identity in the vector
indices. Each $F^\mu$ takes the code into spin one, since its three components on a singlet
transform as a vector.

For a product on $e=ij$, use one interaction $V_e=\mathbf F_i\cdot\mathbf F_j$ with vectors
chosen for this edge. It is a nonnegative sum of exchanges between the blocks. Put
$H_0=\sum_i H_i$ and $P_e=P_iP_j$. The image of the two-block code under $V_e$ has excitation
energy $8$ on these blocks. With logical matrices $U,W$ and offsets $f,g$, \eqref{eq:spin} gives
\begin{equation}\label{eq:exchange}
 -\tfrac18 P_e V_e^2 P_e=-\tfrac1{24}(fI+U)\otimes(gI+W).
\end{equation}
To implement $J A\otimes B$ take $U=-24JA$ and $W=B$. Cancel the induced fields and install
the requested fields by an internal nonnegative exchange sum $B_0$ as above, keeping the known
scalar. All strengths are bounded: the reflection decomposition uses a fixed linear right
inverse followed by a bounded common shift for bounded input, and each block has bounded degree.

\subsection{Energy on and off the code}

For a fixed small $t>0$ put
\[
 K=t^{-2}H_0+t^{-1}\sum_e V_e+B_0,\qquad
 S_e=(V_eP_e-P_eV_e)/8.
\]
Color the block edges in a bounded number of matchings and let $R$ be the resulting ordered
product of $e^{t S_e}$. These are unitary since $S_e^*=-S_e$. As in Lemma~\ref{lem:words},
expand each summand within its bounded light cone. Through orders $2,1,0$ on the three parts,
respectively, this gives
\begin{equation}\label{eq:ordered}
 RKR^*=t^{-2}H_0+t^{-1}\sum_e W_e+C+O(nt),\qquad
 W_e=V_e+[S_e,H_0]=(I-P_e)V_e(I-P_e).
\end{equation}
The last equality uses the excitation energy $8$ and $P_e V_eP_e=0$.
With $Q_i=I-P_i$, bounded incidence gives $\pm\sum_e W_e\preceq C_1\sum_i Q_i$ for a constant
$C_1$. The constant term $C$ is a sum of $O(n)$ bounded local terms of bounded incidence.

Compress each summand of $C$ on the code blocks in its own support. Besides the compression
of $B_0$, the same-edge terms are
\[
 P_e[S_e,V_e]P_e=-\tfrac28 P_eV_e^2P_e,\qquad
 \tfrac12 P_e[S_e,[S_e,H_0]]P_e=\tfrac18 P_eV_e^2P_e.
\]
Mixed terms involve $[S_e,V_{e'}]$ or $[S_e,[S_{e'},H_0]]$ for $e\ne e'$. The inner
commutator in the latter is $-V_{e'}P_{e'}-P_{e'}V_{e'}$. A private endpoint of one edge is
hit by a single vector operator, with at most code projections beside it, so every such
compression vanishes. This is where the absence of parallel block edges matters. The sum of
the local compressions is therefore the target up to a scalar by \eqref{eq:exchange}.

Encode by the code isometries followed by $R^*$. This gives the first estimate of
\eqref{eq:contract} at scale one with error $O(nt)$, since the first two terms in
\eqref{eq:ordered} compress to zero. Decode by $R$ followed on each block by the following
channel: measure $P_i,Q_i$, invert the isometry on the code, and return a fixed state on
failure. The adjoint of this block channel lifts the logical compression of any local summand
of $C$ to a bounded operator on the same blocks. The difference from the summand has zero
clean-clean block. Apply \eqref{eq:defect} with $\tau=t$ to all differences. Their total
charge is at most $O(nt)I+O(t^{-1})\sum_i Q_i$. Since $H_0\succeq4\sum_i Q_i$, its contribution
absorbs this last charge and the $W_e$ charge for small enough $t$. Undoing the conjugation
gives the second estimate in \eqref{eq:contract} with error $O(nt)$. Removing the scalar from
$H_0$ merely changes the recorded shift.

Round every nonnegative exchange strength to the nearest multiple of a common positive mesh
$\mu$. This changes the operator by $O(\mu n)$ in norm, as $\norm{h_{ij}}=3$. Dividing by
$\mu$ gives a loopless multigraph of bounded multiplicity degree, where each edge occurrence
has unit strength. The rounding step has scale $1/\mu$ and tolerance $O(\mu)$ in input units.

\section{Unit weights at fixed energy density}\label{sec:unit}

Let $\mathcal M$ be a loopless multigraph on $m$ vertices with $L$ edge occurrences, counting
multiplicity, and maximum multiplicity degree at most $D\ge1$. Write $K_{\mathcal M}$ for its
exchange sum. The next estimate makes the dependence on $L$ explicit.

\begin{theorem}\label{th:unit}
For each integer $s\ge\max(100,13D)$ there is a simple triangle-free three-colorable graph $G$
with
\[
 N=3m+2sL,\qquad |E|=2m+(s^2+3)L,\qquad \deg_{\max}G\le\max(2+2D,s+1).
\]
There are encoding and decoding channels of depth bounded in terms of $s,D$ only such that
\begin{align*}
 \norm{\enc^*(K_G)-z_s I-a_s K_{\mathcal M}}&\le (103+132D)L/s^2,\\
 K_G&\succeq z_s I+a_s\dec^*(K_{\mathcal M})-(62+169D)L I/s^2,
\end{align*}
where $a_s=8(s-1)/(27s(s+2))\ge1/(4s)$ and $z_s$ is given in \eqref{eq:shift} below.
\end{theorem}

\subsection{The graph and its local energy calculation}

We give the details of the construction and local bounds from Grinko
\cite[Lemmas~2, 4, 5, 7 and (13)--(16)]{grinko} to separate them from the many-edge estimate.
Replace each vertex by a three-spin path. For every occurrence $uv$ take a fresh complete
bipartite graph $K_{s,s}$ with sides $A,B$, remove one marked edge $ab$ ($a\in A,b\in B$),
and join each of $a,b$ to both an end $i$ of the path of $u$ and the middle $j$ of the path
of $v$. Orientations are arbitrary. Each occurrence adds $s^2-1+4$ edges. The graph is simple
even with repeated occurrences; every marked vertex has independent neighbors and without the
attachments all components are bipartite. Color the path ends and unmarked vertices of $A$
with one color, the middles and unmarked vertices of $B$ with a second, and both marks with
a third. The counts and degree bound follow.

The path Hamiltonian $h_{12}+h_{23}$ has eigenvalues $-4,0,2$. Indeed, if the ends have spin
$T$ and the whole path spin $F$, its energy is $2(F(F+1)-T(T+1)-3/4)$, with
$(T,F)=(1,1/2),(0,1/2),(1,3/2)$. Map the computational basis to the two ground states
\[
 (2\ket{010}-\ket{100}-\ket{001})/\sqrt6,\qquad
 (\ket{110}+\ket{011}-2\ket{101})/\sqrt6 .
\]
Direct compression of $X,Y,Z$ gives $2\sig/3$ at either end and $-\sig/3$ in the middle.
Let $H_{\rm paths}$ sum the path Hamiltonians shifted by $4I$ each, and denote the path
code projections by $P_u$. Thus $H_{\rm paths}\succeq4\sum_u(I-P_u)$.

For one mediator let $\mathbf S_A,\mathbf S_B$ be the sums of the spins $\sig/2$ on the two
sides, $\mathbf J=\mathbf S_A+\mathbf S_B$, and put
\[
 D_0=4\mathbf S_A\cdot\mathbf S_B+s(s+2)I
 =2\mathbf J^2+2\bigl(s(s+2)I/2-\mathbf S_A^2-\mathbf S_B^2\bigr).
\]
On the subspace $\Theta$ where both sides have maximum spin $s/2$, the energy is
$2\mathbf J^2$. Each maximum-spin representation occurs once, on the symmetric subspace,
so there is a unique singlet $\Omega$, the ground state. Elsewhere the penalty is at least
$2s$, since lowering a side spin by one decreases its squared spin by $s$.
Write $J_0$ for appending $\Omega$ to the terminals, and $\langle\cdot\rangle$ for compression
by $J_0$. Define
\begin{align*}
 \theta&=\langle h_{ab}\rangle=-(s+2)/s, & R_0&=\theta I-h_{ab},\\
 \mathbf q&=\sig_a+\sig_b, & W&=(\sig_i+\sig_j)\cdot\mathbf q,\\
 V&=R_0+W, & G_0&=D_0+V .
\end{align*}
The value of $\theta$ follows by symmetry over all $s^2$ edges before deletion. The actual
exchange sum of the occurrence, including attachments, is $G_0-(s(s+2)+\theta)I$.

Within $\Theta$ one has
\[
 \Theta\mathbf q\Theta=\tfrac2s\mathbf J\Theta,\qquad
 \Theta R_0\Theta=-\tfrac2{s^2}\mathbf J^2\Theta .
\]
Indeed each marked spin compresses to the average on its side, and $h_{ab}$ to the average
cross edge. Thus $R_0\Omega$ and $q^\nu\Omega$ lie outside $\Theta$. Their $D_0$ energies are
$4s$ and $\Delta=2s+4$, respectively. To see this, the unmarked spins on each side remain
symmetric, so the only possible side spins are $s/2$ and $s/2-1$. A component of $\mathbf q$
changes at most one side and takes total spin zero to one. The scalar $R_0$ preserves total
spin zero, which requires equal side spins, so it lowers both. Moreover
\[
 \langle R_0^2\rangle=v_s=4-4/s^2,\qquad
 \langle q^\mu q^\nu\rangle=d_s\delta_{\mu\nu},\quad d_s=4(s-1)/(3s),\qquad
 \langle R_0q^\nu\rangle=0 .
\]
These follow from $h_{ab}^2=3I-2h_{ab}$, $\mathbf q^2=6I+2h_{ab}$, rotation invariance and
orthogonality of total spins. In particular $\langle V\rangle=0$.
Define the map $\chi$ and terminal operator $K$ by
\begin{align}
 \chi&=-\bigl(R_0/(4s)+W/\Delta\bigr)J_0,\qquad D_0\chi=-VJ_0,\qquad J_0^*\chi=0,\nonumber\\
 K&=J_0^*V\chi=-\frac{v_s}{4s}I-\varepsilon_s\Pi^+_{ij},\qquad
 \varepsilon_s=\frac{8d_s}{\Delta}=\frac{16(s-1)}{3s(s+2)}.\label{eq:terminal}
\end{align}
Here $\langle W^2\rangle=d_s(6I+2h_{ij})=8d_s\Pi^+_{ij}$. It follows that
\begin{equation}\label{eq:size}
 \norm K<19/(3s),\qquad
 \norm\chi^2\le v_s/(16s^2)+8d_s/\Delta^2<3/s^2 .
\end{equation}
The eigenvalues of $W$ on two spin-one pairs are $-8,-4,4$, by addition of the pair spins;
if either pair is a singlet $W=0$. Hence $-9I\preceq W-h_{ab}\preceq3I$, giving
$\norm V\le10.02$ and $\norm{V+(4+2/s)I}\le6$ for $s\ge100$.

\paragraph{A lower bound for one occurrence.}
We recall why the local estimate
\begin{equation}\label{eq:single}
 G_0\succeq K\otimes I-62I/s^2
\end{equation}
requires no hypothesis on the number of other occurrences. Split the mediator space into
$P_0=|\Omega\rangle\langle\Omega|$, $P_1=\Theta-P_0$, $P_2=I-\Theta$.
On $P_1$, writing $\boldsymbol\Sigma=\sig_i+\sig_j$, we have
$\boldsymbol\Sigma\cdot\mathbf J\succeq -2I-\mathbf J^2$ by squaring
$\boldsymbol\Sigma/2+\mathbf J$. Therefore $G_0$ compresses there to at least
$2(1-1/s-1/s^2)\mathbf J^2-4I/s\succeq3.9I$. On $P_2$ the lower bound is
$D_0-10.02I$. The cross block has norm at most $6$ by the centered bound on $V$.
Since $3.8\cdot9.5>36$, the compression off the vacuum dominates
$0.1P_1+P_2(D_0-20I)P_2$.

The vacuum block is zero and couples only to $P_2$. Completing the square with the last
positive block gives a vacuum lower bound, extended by zero on the complement, of
\[
 \widetilde K=-\frac{v_s}{4s-20}I-\frac{8d_s}{\Delta-20}\Pi^+_{ij} .
\]
It is nonpositive, so extension by identity on the mediator instead only lowers the bound.
Finally $s^2\norm{K-\widetilde K}$ is at most
$5s/(s-5)+160s(s-1)/(3(s+2)(s-8))$, decreasing for $s\ge100$ and less than $62$ there.
This proves \eqref{eq:single}.

\subsection{A bounded charge per path}

Write $G_e,K_e,D_e,V_e$ for the corresponding $G_0,K,D_0,V$ at occurrence $e$. Compare
\[
 H'=H_{\rm paths}+\sum_e G_e,\qquad H_{\rm eff}=H_{\rm paths}+\sum_e K_e .
\]
On the path codes the product of terminal polarizations is $-2/9$, so $K_e$ compresses to
$-(v_s/(4s)+3\varepsilon_s/4)I+(\varepsilon_s/18)h_{uv}$. Including the constants removed
from the graph, the total shift and scale are
\begin{equation}\label{eq:shift}
 z_s=-4m-L\left(s(s+2)+\theta+\frac{v_s}{4s}+\frac{3\varepsilon_s}4\right),
 \qquad a_s=\varepsilon_s/18 .
\end{equation}
For the decoder discard the mediators and decode each path independently, returning a fixed
state on a failed code test as in Section~\ref{sec:positive}. The difference of $K_e$ from the
adjoint lift of its compression has norm at most $2\norm{K_e}<13/s$ and zero clean-clean block.
In \eqref{eq:defect} use $\tau=169D/s^2$. The charge on any one path is at most
$D(13/s+1/D)\le2$, covered by its gap of four. Adding the error of \eqref{eq:single} proves
the lower bound of Theorem~\ref{th:unit}.

\subsection{Inserting one mediator at a time}

Start on encoded paths, with all $K_e$ pending. When installing occurrence $e$, replace $K_e$
by $G_e$ and use the isometry on its terminals
\[
 U_e=(J_0+\chi)R,\qquad R=(I+\chi^*\chi)^{-1/2} .
\]
Here $J_0$ appends just the fresh mediator of this occurrence. The map is an isometry since
$J_0^*\chi=0$. Also $\norm R\le1$ and $\norm{I-R}\le3/(2s^2)$. By \eqref{eq:terminal},
\[
 U_e^*G_e U_e=R(K_e+\chi^*V_e\chi)R.
\]
Indeed one cross term is canceled by $\chi^*D_e\chi$ and the vacuum expectation is zero.
By \eqref{eq:size} the difference from $K_e$ has norm at most
$(3\norm{K_e}+3\norm{V_e})/s^2<31/s^2$.

For any old term $T$ not involving the fresh mediator, $J_0^*T\chi=0$ by orthogonality on
that mediator. Hence
\[
 \norm{U_e^*(T\otimes I)U_e-T}\le 6\norm T/s^2.
\]
The difference is exactly zero if $T$ misses both terminals. In particular it is zero for
\emph{every} previously installed large penalty $D_f$. At most two shifted path terms of norm
six and at most $2D$ old $V_f$ or pending $K_f$ terms of norm below eleven can contribute.
The error per insertion is at most $(31+72+132D)/s^2$. Compressions by isometries are
contractions in norm, so the errors telescope to the upper bound in Theorem~\ref{th:unit}.
Order the insertions by a greedy edge coloring of the multigraph with at most $2D-1$ colors.
Within a color the operations are disjoint, giving the required depth. For $L=0$ the path
encoding and decoder alone give the assertions. This completes the proof of Theorem~\ref{th:unit}.

\begin{proof}[Completion of Theorem~\ref{th:compiler}]
Use Lemma~\ref{lem:words}, the four-spin step and rounding, then Theorem~\ref{th:unit}.
At the last step $m=\Theta(n)$, retaining the original sites even if idle, and $L=O(n)$.
Since $a_s\ge1/(4s)$, both errors in multigraph energy units are $O_D(L/s)$.
Choose $s$ sufficiently large but fixed. The forward choice of tolerances in
Section~\ref{sec:local} gives \eqref{eq:contract}; the final scale is $a_s/\mu$.
The counts of Theorem~\ref{th:unit} prove the size claims.
\end{proof}

\section{A separate constant-gap reduction}\label{sec:promises}

The circuit bounds concern a sequence of graphs. We now consider a promise problem on the
\emph{class} of simple, triangle-free, three-colorable graphs with bounded maximum degree.
For $M=|E|>0$ define the loss
\[
 \ell(G)=\frac1M\emin\left(\sum_{ij\in E}\Pi^+_{ij}\right)=1-\frac{\opt(G)}M .
\]
All promise thresholds below are rational. This section does not use either circuit lower bound.

\begin{theorem}[Deterministic reduction at bounded degree]\label{th:promise}
Fix locality $k$, occurrence bound $D$ and a mean-gap floor $\gamma>0$. An input lists $m\ge1$
positive contractions $h_j$ on at most $k$ distinct qubits each, with rational real and imaginary
parts, at most $D$ occurrences per qubit, and cuts $0\le a<b\le1$ with $b-a\ge\gamma$.
There is a deterministic polynomial-time map to the graph class above with $O(m)$ edges
and constants $\Delta_*,\zeta>0$ depending only on $k,D,\gamma$ such that the maximum degree
is at most $\Delta_*$ and, for $H_{\rm in}=\sum_j h_j$,
\[
 \emin(H_{\rm in})/m\le a\ \Longrightarrow\ \ell(G)\le1/8-\zeta,\qquad
 \emin(H_{\rm in})/m\ge b\ \Longrightarrow\ \ell(G)\ge1/8+\zeta .
\]
Equivalently the mean singlet cuts are $7/8+\zeta$ for YES and $7/8-\zeta$ for NO.
\end{theorem}

\begin{proof}
\textbf{Real entries.}
Remove idle qubits and carry empty-support scalars separately without changing the denominator
$m$. Use the local sign construction of Leoveanu-Condrei \cite[Appendix~A.11]{lc}, related to
\cite[Lemma~22]{cmp}. Add one sign qubit per active qubit. For a nonempty support $S$ let
$P_{\pm,S}=\bigotimes_{i\in S}(I\pm Y_i)/2$ on its signs. Replace $h$ by
\[
 h\otimes P_{+,S}+\overline h\otimes P_{-,S}+I\otimes(I-P_{+,S}-P_{-,S}).
\]
The three sign projections are orthogonal and sum to identity. Conjugation interchanges the
first two summands and fixes the last, so this is a real rational positive contraction.
All signs positive realizes the original minimum. Conversely in a fixed sign sector take the
data marginals $\rho_+,\rho_-$ on the two sign classes and use $\rho_+\otimes\overline{\rho_-}$
on the original data. This reproduces the energy of each monochromatic check: conjugating
the negative marginal instead of the operator preserves the real expectation. Mixed checks
cost one in this sector and at most one on the comparison state. Sector coherences do not
contribute. Thus the minima agree, locality at most doubles and degree stays bounded.
This is an argument about minima, not a circuit for conjugating an unknown state.

\medskip\noindent\textbf{Removing $Y$.}
A real symmetric check has zero Pauli coefficients on words with an odd number of $Y$'s, by
transposition. For each remaining word with $2u>0$ such letters, put $X$ at those positions
in one factor $A$ and $Z$ in another $B$, putting all other nonidentity letters in $A$.
The factors commute and their product is the desired word times $(-1)^u$. Absorb signs in a
factor. This is the commuting-product construction of \cite[Lemma~40]{cmp}. Use
\eqref{eq:second} with a fresh mediator for each such product. The exact square in
Lemma~\ref{lem:words} and its ordered compression proof apply despite the overlap. Each
summand after expanding $X_{\rm med}L$ uses only $X,Z$ and identities. We can now apply
Theorem~\ref{th:compiler}.

\medskip\noindent\textbf{Uniform constants and offsets.}
There are at most $km$ active data qubits initially and at most $4^{2k}$ Pauli coefficients
per realified check, each of magnitude at most one by the normalized trace formula.
Round these coefficients on a fixed rational mesh, with norm error at most the sum of the
absolute changes. Zero coefficients can be dropped. Bounded incidence and bounded locality
persist, and the number of sites and terms at every step is $O(m)$. Use the accounting in
Section~\ref{sec:local} with $m$ as the reference size, choosing all tolerances for worst-case
bounds at the given $k,D,\gamma$, not for the instance. This covers lists with very few active
sites as well. For fixed parameters there are only finitely many local coefficients after
rounding and at each successive stage: local sums involve boundedly many terms. The four-spin
basis, reflection coefficients and nonnegative shifts can all be taken algebraic, and $x,t,\mu$
rational. Thus rounding nonnegative strengths on the common mesh $\mu$ can be performed by
fixed tables, including a fixed choice at ties. The potentially large constants here are not
bounds uniform in $1/\gamma$.

Pass from $K_G$ to the triplet sum by adding $3I$ per edge and dividing by four. In particular
the final scale is the positive rational $\lambda=a_s/(4\mu)$. The shifts of the preceding
steps, including \eqref{eq:shift}, are known sums of local constants, so a rational approximation
with any fixed error per original check is computable in polynomial time. Choosing the
simulation and rounding budgets with room for these scalar errors gives a rational $z$ and
triplet sum minimum $E$ satisfying
\begin{equation}\label{eq:scalar}
 \left|E-z-\lambda\emin(H_{\rm in})\right|\le\lambda\gamma m/8 .
\end{equation}
For example, allocate half the right-hand side to the scalar approximation and split the
other half among the fixed number of steps in original units. The inequalities on minima
follow by minimizing the two sides of \eqref{eq:contract}, using an encoded minimizer for the
upper bound. If only a scalar remains, carry it directly in $z$ with the same scale and start
with the empty graph. Add $m$ disjoint single edges of zero minimum triplet loss, so the edge
count $M$ satisfies $m\le M\le Cm$ for a fixed integer $C$. No individual strength or graph
size is used as a new normalization in \eqref{eq:scalar}.

\medskip\noindent\textbf{Centering the cuts.}
Put $t=z+\lambda m(a+b)/2$ and fix a rational
$0<\rho\le\min(1/4,\lambda\gamma/(4C))$. On YES inputs $E-t\le-3\lambda\gamma m/8\le-\rho M$;
on NO inputs $E-t\ge3\lambda\gamma m/8\ge\rho M$. A single edge has minimum triplet loss
zero. A two-edge path has minimum triplet loss $(6-4)/4=1/2$, hence mean $1/4$. If $t<0$,
YES is impossible since $E\ge0$, so return a two-edge path. If $t>M$, NO is impossible since
$E\le M$, so return a single edge. These outputs satisfy the stated cuts with $\zeta=\rho/32$.

Otherwise take $\lceil1/\rho\rceil$ disjoint copies, scaling $M,E,t$ together so $\rho M\ge1$.
This includes both endpoints $t=0,M$. Take $p$ nearest to $4M-2t$, so $2M\le p\le4M$.
Add $p$ disjoint two-edge paths and $15M-2p$ disjoint single edges. The count becomes $16M$,
the new minimum is $E+p/2$, and
\[
 |t+p/2-2M|\le1/4\le\rho M/4 .
\]
Thus on each promised side the mean is separated from $1/8$ by at least
$3\rho/64>\zeta$. Disjoint unions preserve the graph conditions. This also proves the claim for
scalar-only inputs. Connectedness and regularity are not required.
\end{proof}

\subsection{What follows from the external normal form}

Use precisely the convention of \cite[Section~2.1]{lc}. The Hamiltonian quantum PCP conjecture
means QMA-hardness of distinguishing two fixed-gap cases for the minimum mean of explicitly
listed rational positive contractions, for some fixed locality, local dimension and gap floor,
without an occurrence bound. A quantum many-one reduction is uniform, takes polynomial time
and prints a classical instance in the correct case with probability at least $1/2+\epsilon$
for some constant $\epsilon>0$ on every promised input. The next statements use the indicated
external results of Leoveanu-Condrei \cite{lc}; we do not prove the unrestricted degree
reduction here.

\begin{corollary}\label{cor:qpcp}
Using \cite[Corollary~2.3]{lc}, the Hamiltonian quantum PCP conjecture is equivalent to
QMA-hardness, under the above convention, of the promise problem for $\ell(G)$ with cuts
$1/8\pm\zeta$ on simple triangle-free three-colorable graphs of maximum degree at most
$\Delta_*$, for some fixed $\zeta>0$ and $\Delta_*$. Only the triplet projector is used.
\end{corollary}
\begin{proof}
The pair row of that corollary gives fixed cuts and a finite alphabet of real rational pair
projectors on simple bipartite graphs of degree at most three. Apply Theorem~\ref{th:promise}
deterministically, omitting the sign qubits for real inputs. Conversely the triplet projector
is itself a rational positive contraction on two qubits. Forget the graph restriction.
\end{proof}

More explicitly, \cite[Theorem~2.1, Table~1]{lc} gives a randomized classical map from the
unrestricted explicit input with $m\ge1$ checks to that pair row. For fixed input parameters
and repetition count $r\ge1$ it prints $O(rm)$ checks. The cuts and alphabet are independent
of $r$. Every tape preserves YES, and NO is preserved with probability at least $1-e^{-rm}$.
The deterministic second map keeps both guarantees. For a preceding quantum reduction of
advantage $\epsilon$, take a fixed $r$ with $e^{-r}\le\epsilon/2$ and fresh randomness. Even
charging every incorrect prefix as a failure, success is at least $1/2+\epsilon/2$. Malformed
strings can be sent to a fixed legal output: syntactic bounds and local effect tests are
polynomial-time by rational principal minors of bounded order. No promise test is needed.
This does not supply a deterministic unrestricted-degree reduction or prove the conjecture.

\begin{corollary}\label{cor:queries}
Using \cite[Corollary~2.4]{lc}, for each fixed $t\ge1$ the same graph problem, with degree
bound and gap allowed to depend on $t$, is hard for single-proof $\mathsf{QPCP}[t]$ under
quantum polynomial-time many-one reductions of success at least $2/3$. Here query indices
are measured and may be adaptive, completeness and soundness are $2/3$ and $1/3$, and the
gate set is Hadamard, $S,T,X$, CNOT and Toffoli.
\end{corollary}
\begin{proof}
The cited corollary already outputs the bounded-degree pair row with fixed cuts for this $t$.
Append only Theorem~\ref{th:promise}. Its classical computation can be implemented reversibly
in the given model, so there is no additional failure probability.
\end{proof}

\end{document}